\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=0.94in]{geometry}
\usepackage{array,booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=6pt]{caption}
\definecolor{inkblue}{RGB}{24,68,94}
\definecolor{softbg}{RGB}{245,248,251}
\usepackage[colorlinks=true,linkcolor=blue!42!black,citecolor=blue!42!black,urlcolor=blue!48!black]{hyperref}
\hypersetup{
  pdftitle={Lower bounds of 32 and 39 for binary matrix multiplication},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfkeywords={matrix multiplication, tensor rank, bilinear complexity, lower bounds, finite fields, disjoint supports, linear programming, character sums}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\row}{\operatorname{row}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\allowdisplaybreaks

\title{\bfseries Lower bounds of 32 and 39 for\\binary matrix multiplication}
\author{Peiwei Wu\thanks{ORCID: \href{https://orcid.org/0009-0008-3096-1669}{\nolinkurl{0009-0008-3096-1669}}.} \qquad Qian Peng\thanks{Corresponding author. E-mail: \href{mailto:qianpeng@student.unimelb.edu.au}{\nolinkurl{qianpeng@student.unimelb.edu.au}}. ORCID: \href{https://orcid.org/0009-0009-2486-2485}{\nolinkurl{0009-0009-2486-2485}}.}}
\date{Version 1.1.0 $\cdot$ 5 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that over the two-element field $\F_2$ the exact bilinear ranks of the $3 \times 4 \times 4$ and $4 \times 4 \times 4$ matrix multiplication tensors satisfy
\[
  R_{\F_2}(\langle 3,4,4\rangle) \ge 32, \qquad R_{\F_2}(\langle 4,4,4\rangle) \ge 39.
\]
By reduction modulo~$2$, both lower bounds also hold for exact bilinear algorithms with integer coefficients (and rational coefficients whose denominators are all odd). The proofs double-count pairs of input matrices in distinct slots of one decomposition whose active term supports are disjoint. A full-rank rectangular or rank-three square input forces many disjoint rank-one partners via Sylvester's rank inequality. Counting in the reverse direction fixes a rank-one input, selects substitution pivots outside its active support, and bounds the space of disjoint partners using published lower bounds for quotients of $\langle 3,3,4\rangle$ by subspaces of $M_{3,3}(\F_2)$; for $\langle 4,4,4\rangle$, the disjoint space in $M_{3,4}(\F_2)$ is restricted once more along each of the $15$ lines of $\F_2^4$. Both contradictions reduce to integer inequalities ($1136 > 900$ and $33696 > 6750$).

We also chart the boundaries of this framework. Exact rational witnesses show that unlabelled rank-and-weight disjoint-support linear programs alone cannot prove $33$ for $\langle 3,4,4\rangle$ or $40$ for $\langle 4,4,4\rangle$. At length~$39$, term-labeled graph and two-rank character-polynomial obstructions refute the archived $39$-entry rational witness and force every genuine $39$-term algorithm to obey an explicit two-rank weight dichotomy; a refined $51$-entry witness with integral single-test counts and integral degree-$1,2$ totals summed over the three slots survives those bounds, and is refuted separately by its degree-$3$ zero-sum triple count ($39/1024$) and by a $4$-dimensional line-code weight inequality ($1865 > 1629$). Finally, as an independent test on $\langle 3,3,3\rangle$, we prove $R_{\F_2}(\langle 3,3,3\rangle) \ge 22$ using only proper quotient bounds capped at~$20$, and exhibit $22$ explicit binary $3 \times 3$ matrices satisfying every untruncated single-slot proper-quotient capacity.
\end{abstract}


\section{Introduction}

The tensor rank $R_K(\langle a,b,c\rangle)$ of the matrix multiplication tensor $\langle a,b,c\rangle$ over a field~$K$ is the minimum number of noncommutative multiplications in a bilinear algorithm multiplying an $a \times b$ matrix by a $b \times c$ matrix. Since Strassen's $2 \times 2$ algorithm \cite{Str69}, small formats have served both as recursive building blocks and as concrete benchmarks for lower-bound methods. Over~$\F_2$, computation shapes both sides of the gap: the best known upper bounds are $23$ for $\langle 3,3,3\rangle$ (Laderman \cite{Lad76}), $29$ for $\langle 3,3,4\rangle$ and $38$ for $\langle 3,4,4\rangle$ (Smirnov \cite{Smi13}), and $47$ for $\langle 4,4,4\rangle$ (Fawzi et al.~\cite{FBH22}; outside characteristic two the best known bound is~$48$ \cite{Nov25,DPS25}).

For more than two decades the strongest general lower bounds for these formats were Bl\"aser's inequalities \cite{Bla99,Bla03}: $R(\langle 3,3,3\rangle) \ge 19$, $R(\langle 3,3,4\rangle) \ge 24$, $R(\langle 3,4,4\rangle) \ge 28$, and $R(\langle 4,4,4\rangle) \ge 34$. Over~$\F_2$, computer-assisted substitution methods combining subspace orbit tables with exhaustive profile searches recently advanced all of these bounds. D'Ambrosio determined $R_{\F_2}(\langle 2,3,4\rangle) = 20$ \cite{DAm26}. Wang introduced an automated orbit-classification and dynamic-programming framework \cite{Wan26a}, proving $R_{\F_2}(\langle 3,3,3\rangle) \ge 20$, $R_{\F_2}(\langle 3,3,4\rangle) \ge 25$, and $R_{\F_2}(\langle 3,4,4\rangle) \ge 29$. Subsequent work raised $R_{\F_2}(\langle 3,3,3\rangle)$ to~$21$ (Wang \cite{Wan26b} and Yang et al.~\cite{Yan26}, who introduced the split flattening), to~$22$ (Rudich and Rousseau \cite{RR26}), and to the exact rank~$23$ (Tomar \cite{Tom26a}, formally verified in Lean~4). Most recently, Tomar \cite{Tom26b} proved $R_{\F_2}(\langle 3,3,4\rangle) \ge 27$ via Lean-verified point-quotient searches and deduced $R_{\F_2}(\langle 3,4,4\rangle) \ge 31$ and $R_{\F_2}(\langle 4,4,4\rangle) \ge 35$ by single-step and two-step substitutions \cite{Pan66,HK71}.

\paragraph{The gap and main result.}
In \cite{Tom26b}, passing from $\langle 3,3,4\rangle \ge 27$ to $\langle 3,4,4\rangle \ge 31$ and $\langle 4,4,4\rangle \ge 35$ uses only the scalar rank of $\langle 3,3,4\rangle$, gaining $4$ per dimension step. That reduction discards both the full $710$-class table of quotient lower bounds for $\langle 3,3,4\rangle$ already certified inside the proof of~$27$ and the global interaction among tests in distinct slots of one decomposition. Examining equality in two substitutions together with character sums on $\GL_4(\F_2)$ already lifts $R_{\F_2}(\langle 4,4,4\rangle)$ to~$36$ and~$37$ using only Tomar's scalar and point bounds (archived as standalone companion checks in our repository). Coupling disjoint-support double counting with the $710$-class quotient table for $\langle 3,3,4\rangle$ produces a much larger leap.

\begin{theorem}\label{thm:main}
Over $\F_2$, the exact bilinear ranks of $\langle 3,4,4\rangle$ and $\langle 4,4,4\rangle$ satisfy
\[
  R_{\F_2}(\langle 3,4,4\rangle) \ge 32, \qquad R_{\F_2}(\langle 4,4,4\rangle) \ge 39.
\]
Consequently, every exact bilinear algorithm computing $\langle 3,4,4\rangle$ or $\langle 4,4,4\rangle$ with integer coefficients (or rational coefficients whose denominators are all odd) uses at least $32$ or $39$ multiplications, respectively.
\end{theorem}

Theorem~\ref{thm:main} raises the binary $4 \times 4$ lower bound by~$4$ over Tomar's~$35$ and by~$5$ over Bl\"aser's~$34$, narrowing the binary rank intervals to $R_{\F_2}(\langle 3,4,4\rangle) \in [32,38]$ and $R_{\F_2}(\langle 4,4,4\rangle) \in [39,47]$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.80cm, y=0.98cm, >=stealth,
  box/.style={draw=inkblue!70, fill=softbg, rounded corners=2.5pt, align=center,
              font=\footnotesize, inner xsep=5pt, inner ysep=5pt, line width=0.65pt, minimum width=4.3cm},
  midbox/.style={draw=inkblue!85, fill=white, rounded corners=2.5pt, align=center,
              font=\small, inner xsep=6pt, inner ysep=5pt, line width=0.85pt, minimum width=5.0cm},
  arr/.style={->, draw=inkblue!80, line width=0.75pt},
  lbl/.style={font=\footnotesize, text=black!85, align=center}
]
  \node[box] (rk3) at (-4.6, 2.7) {High-rank test $Y$\\($\rk Y = 3$: $2520$ or $37800$ tests)};
  \node[box] (rk1) at (4.6, 2.7) {Rank-one test $X = y u^{\mathsf T}$\\($225$ tests in square slot)};
  \node[midbox] (pairs) at (0, 0.1) {Disjoint-support pairs $(X,Y)$\\across distinct slots: $I(X) \cap I(Y) = \varnothing$};
  \node[box] (piv) at (4.6, -2.65) {Inactive pivots outside $I(X)$\\$R_4(Z) \le r - w - 4 + p$ (Lemma~\ref{lem:pivots})};
  \node[box] (lines) at (-4.6, -2.65) {$M_{3,3}$ quotient table ($710$ orbits)\\+ $15$-line cut for $M_{3,4}$ (Lemma~\ref{lem:15lines})};

  \draw[arr] (rk3.south) -- node[lbl, left=5pt]{Sylvester + activation counts\\$\#\text{pairs} \ge 1136$ (rect.)\\$\#\text{pairs}/3 \ge 33696$ (sq.)} (pairs.north west);
  \draw[arr] (rk1.south) -- node[lbl, left=6pt, yshift=4pt]{Cap $n_3(Z)$ per weight $w$\\$\#\text{pairs} \le 900$ (rect.)\\$\#\text{pairs}/3 \le 6750$ (sq.)} (pairs.north east);
  \draw[arr] (rk1.east) to[out=-18, in=18, looseness=0.7] node[lbl, right=3pt]{disjoint\\space $Z$} (piv.east);
  \draw[arr] (piv.west) -- node[lbl, above=3pt]{budget $L$\\dim.\ $d$} (lines.east);
  \draw[arr] (lines.north) -- node[lbl, left=5pt]{bootstraps $w \ge m_0$\\and caps $n_3(Z)$} (pairs.south west);
\end{tikzpicture}
\caption{Double-counting architecture of Theorem~\ref{thm:main}. Comparing the Sylvester lower bound from rank-three inputs against the quotient-table upper bound from rank-one inputs yields $1136 \le \#\text{pairs} \le 900$ for $\langle 3,4,4\rangle$ at length~$31$, and $33696 \le \#\text{pairs}/3 \le 6750$ (total $101{,}088 \le \#\text{pairs} \le 20{,}250$ across the six ordered pairs of slots) for $\langle 4,4,4\rangle$ at length~$38$.}
\label{fig:architecture}
\end{figure}

\paragraph{Overview of the proofs and companion findings.}
In a decomposition of length~$r$, each input matrix~$X$ in a fixed slot activates a support $I(X) \subseteq \{1,\dots,r\}$ of size $w(X) = |I(X)|$. Two input matrices in distinct slots with disjoint supports must have zero cyclic product. Figure~\ref{fig:architecture} summarizes the double count:
\begin{enumerate}
  \item \emph{Lower count (from rank-three tests).} A full-rank $3 \times 4$ input or a rank-three $4 \times 4$ input induces a rank-$12$ contraction whose disjoint partners in the other slots consist purely of rank-one matrices (and zero). Sylvester's rank inequality lower-bounds the dimension of those disjoint spaces in terms of $w(X)$, and exact entrywise activation counts sum this lower bound over all rank-three tests.
  \item \emph{Upper count (from rank-one tests).} Fixing a rank-one input $X = y u^{\mathsf T}$ of weight~$w$ in a $4 \times 4$ slot, we choose substitution pivots outside $I(X)$ whenever possible (Section~\ref{sec:pivots}). Quotienting by the active projected span eliminates both $I(X)$ and the inactive pivots, yielding $R_4(Z) \le r - w - 4 + p$ for the space $Z$ of disjoint tests in a neighboring slot. For $\langle 3,4,4\rangle$, $Z \subseteq M_{3,3}(\F_2)$ is matched directly against the $710$ subspace orbits (Section~\ref{sec:rect}). For $\langle 4,4,4\rangle$, $Z \subseteq M_{3,4}(\F_2)$ either has a common right kernel (reducing directly to $M_{3,3}(\F_2)$) or restricts along all $15$ nonzero vectors $v \in \F_2^4$ to subspaces $Z_v \subseteq M_{3,3}(\F_2)$ at budget $L - 4$ (Section~\ref{sec:square}). Bootstrapping the minimum rank-one weight from $6$ to $12$ caps the number of rank-three disjoint partners at~$15$ per neighboring slot, yielding $33696 \le 6750$.
\end{enumerate}

Section~\ref{sec:limits} charts the limits of this approach. Six exact rational witnesses for the three-slot rank-and-weight linear relaxation (including $\langle 3,4,4\rangle$ at length~$32$ and $\langle 4,4,4\rangle$ at length~$39$) show that unlabelled rank-and-weight inequalities alone cannot exclude $32$ or $39$. For length~$39$ of $\langle 4,4,4\rangle$, we recover label-sensitive constraints through a common-neighbor graph inequality and an exact two-rank character identity (forcing either an invertible weight outside $\{18,19,20\}$ or at least $594$ rank-two tests of weight $13\text{--}25$ in every slot), which refute the archived $39$-entry rational witness; a refined $51$-entry witness with integral single-test counts and integral degree-$1,2$ totals summed over the three slots survives those constraints and is refuted separately by its degree-$3$ zero-sum triple count ($39/1024$) and by a $4$-dimensional line-code weight inequality ($1865 > 1629$). Section~\ref{sec:333} tests single-slot coefficient counting on $\langle 3,3,3\rangle$: we prove $R_{\F_2}(\langle 3,3,3\rangle) \ge 22$ using only proper quotient bounds capped at~$20$, and exhibit $22$ explicit matrices in $M_{3,3}(\F_2)$ passing every untruncated single-slot proper-quotient capacity. Section~\ref{sec:verif} records the reproducible verifiers, pinned inputs, and author contributions.

\section{Conventions, published inputs, and provenance}\label{sec:inputs}

All vector spaces and matrices are over $\F_2$ unless stated otherwise. Write $M_{a,b} = \F_2^{a \times b}$ and $M_m = M_{m,m}$. We work with the cyclic matrix multiplication tensor
\[
  T_{a,b,c} = \sum_{i=1}^a \sum_{j=1}^b \sum_{k=1}^c E_{ij} \otimes E_{jk} \otimes E_{ki} \in M_{a,b} \otimes M_{b,c} \otimes M_{c,a},
\]
equipped on each matrix space $M_{u,v}$ with the entrywise pairing $\langle X, D \rangle = \sum_{i,j} X_{ij} D_{ij} = \tr(X^{\mathsf T} D) \in \F_2$. A decomposition of length~$r$ writes $T_{a,b,c} = \sum_{t=1}^r A_t \otimes B_t \otimes C_t$. Cyclic permutations $(A_t, B_t, C_t) \mapsto (B_t, C_t, A_t)$ and cycle reversal with transposition $(A_t, B_t, C_t) \mapsto (A_t^{\mathsf T}, C_t^{\mathsf T}, B_t^{\mathsf T})$ preserve tensor rank and identify $T_{a,b,c}$ with $T_{b,c,a}$ and $T_{b,a,c}$, respectively.

Contracting the $a \times b$ slot of $T_{a,b,c}$ against a test matrix $X \in M_{a,b}$ of rank~$j$ gives the bilinear form $\sum_{i,j',k} X_{ij'} E_{j'k} \otimes E_{ki} \in M_{b,c} \otimes M_{c,a}$. Grouping rows and columns by~$k$ exhibits $c$ diagonal copies of $X^{\mathsf T}$, so the contraction has ordinary matrix rank $cj$. For $j = 1$, writing $X = y u^{\mathsf T}$ ($y \in \F_2^a \setminus \{0\}$, $u \in \F_2^b \setminus \{0\}$), its two images in $M_{b,c}$ and $M_{c,a}$ are the $c$-dimensional \emph{rulings} $\{u w^{\mathsf T} : w \in \F_2^c\}$ and $\{w y^{\mathsf T} : w \in \F_2^c\}$.

For a test $X$ in a slot with coefficients $(D_t)_{t=1}^r$, write
\[
  I(X) = \{t \in \{1,\dots,r\} : \langle X, D_t \rangle = 1\}, \qquad w(X) = |I(X)|
\]
for its active support and weight. The contraction against $X$ equals $\sum_{t \in I(X)} B_t \otimes C_t$, so the two active coefficient spans contain the images of the contraction, and Sylvester's rank inequality bounds their dimensions $d_B, d_C$ by
\begin{equation}\label{eq:sylvester}
  d_B + d_C \le w(X) + c \rk(X).
\end{equation}
If two tests $X, Y$ in distinct slots have $I(X) \cap I(Y) = \varnothing$, then $Y$ annihilates the active coefficient span of $X$, and hence annihilates the image of the contraction against~$X$. In cyclic order, $I(X) \cap I(Y) = \varnothing$ for $X \in M_{a,b}$ and $Y \in M_{b,c}$ forces $X Y = 0$.

\paragraph{Restricted and quotient ranks.}
For a subspace $Z \subseteq M_{u,v}$, denote by $R_p(Z)$ the tensor rank of $T_{u,v,p}$ restricted to tests in $Z$ in the $u \times v$ slot with remaining physical index~$p$. Equivalently, putting $W = Z^\perp \subseteq M_{u,v}$, $R_p(Z) = R(T_{u,v,p} \bmod W)$ is the minimum number of terms in a decomposition of $T_{u,v,p}$ whose $u \times v$ coefficient lies outside~$W$ \cite[Lemma~2.1]{Tom26b}. Write $\col(Z) \subseteq \F_2^u$ for the joint column span of all matrices in~$Z$ and $\row(Z) \subseteq \F_2^v$ for their joint row span.

\begin{lemma}[Repetition-lift lower bound]\label{lem:lift}
For every subspace $Z \subseteq M_{u,v}$ and every integer $p \ge 1$,
\[
  R_{p+1}(Z) \ge R_p(Z) + \max\bigl(\dim\col(Z),\, \dim\row(Z)\bigr).
\]
\end{lemma}

\begin{proof}
Set $h = \dim\col(Z)$ and $g = \dim\row(Z)$. By cycle reversal and transposition it suffices to prove $R_{p+1}(Z) \ge R_p(Z) + g$. Choose $P \in \GL_u(\F_2)$ and $Q \in \GL_v(\F_2)$ so that $P\,\col(Z) = \spn\{e_1,\dots,e_h\}$ and $Q^{\mathsf T}\,\row(Z) = \spn\{e_1,\dots,e_g\}$. Applying the rank-preserving symmetry $(A,B,C) \mapsto (P^{-\mathsf T} A Q^{-\mathsf T},\, Q^{\mathsf T} B,\, C P^{\mathsf T})$ replaces $Z$ by $Z' = P Z Q$, whose matrices are all supported in the top-left $h \times g$ block and whose rows (restricted to $\{1,\dots,g\}$) span all of $\F_2^g$. Compressing the first slot to its top-left $h \times g$ block, the second slot to its top $g$ rows, and the third slot to its left $h$ columns leaves the restricted tensor unchanged.

Take a length-$r$ decomposition $\sum_{t=1}^r (A'_t \bmod (Z'_0)^\perp) \otimes B'_t \otimes C'_t$ of this compressed tensor with $B'_t \in M_{g,p+1}$ and $C'_t \in M_{p+1,h}$, where $Z'_0 \subseteq M_{h,g}$ is the top-left restriction of~$Z'$. Let $b_t = B'_t e_{p+1} \in \F_2^g$ be the last column of $B'_t$. We claim $\spn\{b_t : 1 \le t \le r\} = \F_2^g$. Indeed, if a nonzero $w \in \F_2^g$ satisfied $w^{\mathsf T} b_t = 0$ for all~$t$, then pairing the second slot against $w e_{p+1}^{\mathsf T}$ would kill every term of the decomposition. Yet contracting the compressed tensor against $D_0 \in Z'_0$ in the first slot and $w e_{p+1}^{\mathsf T}$ in the second yields $e_{p+1}(D_0 w)^{\mathsf T} \in M_{p+1,h}$, forcing $D_0 w = 0$ for every $D_0 \in Z'_0$. Thus $w$ is orthogonal to every row of every matrix in $Z'_0$, contradicting that those rows span $\F_2^g$.

Select $g$ pivot indices whose vectors $b_t$ form a basis of $\F_2^g$. Project the second slot onto $\{B' \in M_{g,p+1} : B' e_{p+1} = 0\}$ along the span of the $g$ pivot matrices (fixing every matrix unit in the first $p$ columns) and delete the $(p+1)$-st row of every $C'_t$. This removes the $g$ pivots and yields a length-$(r-g)$ decomposition of the compressed tensor at repetition size~$p$, proving $r - g \ge R_p(Z)$.
\end{proof}

\paragraph{Published $3 \times 3$ quotient inputs and provenance.}
The external numerical inputs are representatives of all $710$ orbits of subspaces $W \subseteq M_{3,3}$ under the left-right action of $G_0 = \GL_3(\F_2) \times \GL_3(\F_2)$, including the zero space ($W = 0$) and the three point orbits (spanned by a matrix of rank $1, 2$, or $3$). Enumerating the full $G_0$-action on each representative produces $710$ distinct orbits whose cardinalities in dimensions $0$ through $9$ sum separately to
\[
  1,\; 511,\; 43435,\; 788035,\; 3309747,\; 3309747,\; 788035,\; 43435,\; 511,\; 1,
\]
totalling all $\sum_{k=0}^9 \binom{9}{k}_2 = 8{,}283{,}458$ subspaces of $M_{3,3}$.

We read two hash-pinned TSV tables from Tomar's public archive \cite{Tom26b} at commit \texttt{22f87dd7\allowbreak 05718246\allowbreak e3256f4c\allowbreak b5b5bc47\allowbreak 311eb53d} of \texttt{tejasvi/rank444-f2}:
\begin{itemize}
  \item \texttt{seeded334.tsv} (SHA-256 \texttt{550d5618\allowbreak f85ed581\allowbreak a6aadf0a\allowbreak e99be07a\allowbreak 3d52f2c1\allowbreak 76840398\allowbreak 7e3dac07\allowbreak c22f643e}), which records for each class $W$ Wang's certified rectangular quotient bound \texttt{wang334} \cite{Wan26a} and Tomar's Lean-verified three-dimensional quotient bound \texttt{final333} \cite{Tom26a}. Putting $Z = W^\perp$, we take
  \[
    \operatorname{base}(W) = \max\bigl(\texttt{wang334}(W),\; \texttt{final333}(W) + \max(\dim\col(Z), \dim\row(Z))\bigr),
  \]
  justified by Lemma~\ref{lem:lift}. In particular, for the rank-one point class (index~$706$), $\texttt{final333} = 21$ and $\dim\col(Z) = \dim\row(Z) = 3$, giving $R_4(D^\perp) \ge 24$.
  \item \texttt{table\_v2.tsv} (SHA-256 \texttt{06915f50\allowbreak 549de210\allowbreak 3b62200d\allowbreak 0c5c63e9\allowbreak 198ebf59\allowbreak a67275c8\allowbreak 186efaa1\allowbreak 8560f792}), which records the column \texttt{lb\_used} of quotient bounds used in Tomar's two point searches. For the square bound we take $\operatorname{strong}(W)$ to be the maximum of $\operatorname{base}(W)$, \texttt{lb\_used} (when present), $26$ for the two point orbits of rank~$2$ and~$3$ \cite[Proposition~3.2 and Sections~4--6]{Tom26b}, and $27$ for $W = 0$ \cite[Theorem~1.1]{Tom26b}.
\end{itemize}

An audit of all $710$ rows confirms that among the $706$ classes of dimension $2$ to $9$, exactly $702$ carry numeric entries in \texttt{lb\_used}, every one of which satisfies $\operatorname{base}(W) \le \texttt{lb\_used} \le \texttt{cert\_lb}$ and is formally verified via \texttt{hcls\_all} in Tomar's \texttt{B334} Lean~4 archive \cite{Tom26b} (including all $47$ rows raised above $\operatorname{base}(W)$). The zero space ($\ge 27$) and the two non-rank-one points ($\ge 26$) are likewise Lean-verified in \cite{Tom26b}, while the rank-one point (index~$706$, $\ge 24$) lifts via Lemma~\ref{lem:lift} from Tomar's Lean-verified $\langle 3,3,3\rangle$ archive ($\texttt{final333} = 21$) \cite{Tom26a}. The remaining four classes of dimension $2$ to $9$ have empty \texttt{lb\_used}:
\begin{itemize}
  \item Classes~$689$ (dimension~$2$, spanned by $E_{11}, E_{12}$, codes \texttt{1,2}) and~$690$ (dimension~$2$, spanned by $E_{11}, E_{21}$, codes \texttt{1,8}), for which Tomar's Lean dispatch table \texttt{B334/Tab2/Data.lean} records $\texttt{lbOf}\ 689 = \texttt{lbOf}\ 690 = 0$ (although \texttt{seeded334.tsv} lists $\texttt{wang334} = 23$ for class~$689$ and \texttt{table\_v2.tsv} prints $\texttt{cert\_lb} = 23$ for class~$690$). Rather than invoking $\texttt{cert\_lb} = 23$ for class~$690$, we cap both $\operatorname{base}(W)$ and $\operatorname{strong}(W)$ at~$22$ for classes~$689$ and~$690$ throughout Theorems~\ref{thm:rect} and~\ref{thm:square}: class~$689$ is strictly contained in class~$596$ (basis \texttt{1,2,12}, $\texttt{lbOf}\ 596 = 22$) and class~$690$ is strictly contained in class~$601$ (basis \texttt{1,8,20}, $\texttt{lbOf}\ 601 = 22$), so quotienting by a larger subspace can only lower tensor rank, yielding $R_4(W_{689}^\perp), R_4(W_{690}^\perp) \ge 22$ directly from Tomar's Lean theorem \texttt{hcls\_all}.
  \item The two transpose-equivalent classes~$594$ and~$602$ (full first row or full first column, corresponding to $\langle 2,3,4\rangle$), which carry bound~$19$ in Wang's certified table \cite{Wan26a} (and exact rank~$20$ by D'Ambrosio \cite{DAm26}).
\end{itemize}
Our verifier recomputes every basis span, both rank histograms of $W$ and $Z$, the lift gain, and the subspace inclusions $W_{689} \subset W_{596}$ and $W_{690} \subset W_{601}$ directly from the orbit representatives, enforcing the cap~$22$ on classes~$689$ and~$690$.

\section{Choosing pivots outside an active support}\label{sec:pivots}

The link between a rank-one test and the published $M_{3,3}$ quotient bounds is a substitution that selects as many pivots as possible outside the active support of that test.

\begin{lemma}[Pivot selection outside an active support]\label{lem:pivots}
Consider a length-$r$ decomposition $T_{c,m,m} = \sum_{t=1}^r A_t \otimes B_t \otimes C_t$ with square middle slot $B_t \in M_m$ and adjacent slots $A_t \in M_{c,m}$, $C_t \in M_{m,c}$. Fix a rank-one test $X = y u^{\mathsf T} \in M_m$ ($y, u \in \F_2^m \setminus \{0\}$) in the middle slot, with active support $I(X)$ of size $w = w(X)$. Let $Z \subseteq M_{m-1,c}$ be the space of tests in slot~$C$ whose supports are disjoint from $I(X)$, identified rank-preservingly via projection modulo $\langle u \rangle$. Then there exists an integer $p$ with $1 \le p \le \min(m, \lfloor w/c \rfloor)$ such that
\begin{equation}\label{eq:pivot-bound}
  R_m(Z) \le r - w - m + p.
\end{equation}
Moreover, if every nonzero rank-one test in slot~$B$ has weight at least $m_0$ and $w < 2m_0$, then $p = 1$. The analogous bound holds for the other adjacent slot~$A$ by cycle reversal and transposition.
\end{lemma}

\begin{proof}
For each $t$, $\langle z u^{\mathsf T}, B_t \rangle = z^{\mathsf T} B_t u$. The vectors $\{B_t u : 1 \le t \le r\}$ span $\F_2^m$, because for every nonzero $z \in \F_2^m$ the contraction against $z u^{\mathsf T}$ has rank $c \ge 1$ and cannot vanish identically. Define the inactive span
\[
  U_{\mathrm{out}} = \spn\{B_t u : t \notin I(X)\} \subseteq \F_2^m, \qquad \dim U_{\mathrm{out}} = m - p.
\]
Its annihilator $U_{\mathrm{out}}^\perp = \{z \in \F_2^m : I(z u^{\mathsf T}) \subseteq I(X)\}$ has dimension~$p$, and $y \in U_{\mathrm{out}}^\perp \setminus \{0\}$, so $1 \le p \le m$.

To bound~$p$, choose bases of $\F_2^m$ in which $u = e_m$ and $U_{\mathrm{out}}^\perp = \spn\{e_1,\dots,e_p\}$. Restricting the middle-slot test space to $\spn\{e_1 e_m^{\mathsf T}, \dots, e_p e_m^{\mathsf T}\}$ annihilates every term $t \notin I(X)$, so the restricted tensor $\sum_{i=1}^c \sum_{j=1}^p E_{ij} \otimes E_{jm} \otimes E_{mi}$ is a sum of at most $w = |I(X)|$ rank-one tensors. Flattening the first slot against the last two slots produces a matrix of rank $cp$ (the $cp$ basis elements $E_{ij}$ pair with the $cp$ linearly independent tensors $E_{jm} \otimes E_{mi}$). Therefore $cp \le w$, giving $p \le \min(m, \lfloor w/c \rfloor)$. If additionally every rank-one test in slot~$B$ has weight at least $m_0$ and $w < 2m_0$, then $p = 1$: otherwise some $z \in U_{\mathrm{out}}^\perp \setminus \{0, y\}$ gives nonzero rank-one tests $z u^{\mathsf T}$ and $(z + y) u^{\mathsf T}$ whose supports lie in $I(X)$ and partition it (since $z^{\mathsf T} B_t u + (z+y)^{\mathsf T} B_t u = y^{\mathsf T} B_t u = 1$ for every $t \in I(X)$), forcing $w \ge 2m_0$.

Now choose $m - p$ inactive pivot indices $P_{\mathrm{out}} \subseteq \{1,\dots,r\} \setminus I(X)$ whose evaluations $B_t u$ form a basis of $U_{\mathrm{out}}$, and extend them by $p$ indices from $I(X)$ to a set $P$ of $m$ pivots whose $B_t u$ form a basis of $\F_2^m$. Let $L \colon M_m \to \{B \in M_m : B u = 0\}$ be the linear projection killing $\spn\{B_t : t \in P\}$, and let $\pi \colon \F_2^m \to \F_2^m / \langle u \rangle$ be the quotient map applied to the columns of $C_t \in M_{m,c}$. In coordinates with $u = e_m$, $L$ fixes every matrix unit $E_{jk}$ with $k < m$ while $\pi$ kills the $k = m$ row of $C_t$, so applying $L$ to slot~$B$ and $\pi$ to slot~$C$ removes all $m$ pivots in $P$ and yields a decomposition of $T_{c, m, m-1}$ (cyclically $T_{m-1, c, m}$).

Let $W = \spn\{\pi C_t : t \in I(X)\} \subseteq M_{m-1,c}$. Every test in slot~$C$ disjoint from $I(X)$ annihilates the active span $\spn\{C_t : t \in I(X)\}$, which already contains the ruling $\{u w^{\mathsf T} : w \in \F_2^c\} = \ker(C \mapsto \pi C)$. Hence the disjoint test space in slot~$C$ identifies rank-preservingly with $Z = W^\perp \subseteq M_{m-1,c}$. Quotienting the projected slot $M_{m-1,c}$ of $T_{m-1,c,m}$ by $W$ eliminates every term in $I(X)$ together with the $m - p$ inactive pivots in $P_{\mathrm{out}}$ (which are disjoint from $I(X)$), leaving at most $r - w - (m - p)$ terms. This establishes~\eqref{eq:pivot-bound}.
\end{proof}

\section{The rectangular lower bound \texorpdfstring{$R_{\F_2}(\langle 3,4,4\rangle) \ge 32$}{R(3,4,4) >= 32}}\label{sec:rect}

\begin{theorem}\label{thm:rect}
Over $\F_2$, $R_{\F_2}(\langle 3,4,4\rangle) \ge 32$.
\end{theorem}

\begin{proof}
Suppose for contradiction that $T_{3,4,4} = \sum_{t=1}^{31} A_t \otimes B_t \otimes C_t$ is a length-$31$ decomposition, with $A_t \in M_{3,4}$, $B_t \in M_4$, and $C_t \in M_{4,3}$. Since $R_{\F_2}(\langle 3,4,4\rangle) \ge 31$ \cite[Theorem~1.1]{Tom26b}, every term is nonzero.

\emph{Step 1: Every rectangular coefficient has rank at least~$2$.}
By cycle reversal and transposition it suffices to rule out $\rk(C_{t_0}) = 1$. If $\rk(C_{t_0}) = 1$, let $u \in \F_2^4 \setminus \{0\}$ span the column space of $C_{t_0}$. Because every rank-one contraction of the middle slot~$B$ has rank $3 \ge 2$, the evaluations $\{B_t u : t \neq t_0\}$ still span $\F_2^4$ (otherwise some nonzero $z$ would give a rank-one test $z u^{\mathsf T}$ supported only on $\{t_0\}$, contradicting rank~$3$). Choosing $4$ pivots avoiding $t_0$ and quotienting the columns of $C_t$ by $\langle u \rangle$ kills the $4$ pivots as well as term~$t_0$, leaving at most $31 - 5 = 26$ terms for $T_{3,4,3} \cong T_{3,3,4}$, contradicting $R_{\F_2}(\langle 3,3,4\rangle) \ge 27$.

\emph{Step 2: Minimum weight $w \ge 5$ and projected multiplicity bounds.}
Fix any nonzero rank-one test $X = y u^{\mathsf T}$ in the square slot~$B$, of weight $w = w(X)$. In each rectangular slot, the active coefficient span contains a $3$-dimensional ruling of rank-one matrices, and by Step~1 every active coefficient has rank at least~$2$ and hence lies outside that ruling. Both active spans therefore have dimension at least~$4$, so Sylvester's inequality~\eqref{eq:sylvester} gives $w \ge 4 + 4 - 3 = 5$. Consequently, for any fixed $u \in \F_2^4 \setminus \{0\}$ and any four forbidden indices, the remaining vectors $B_t u$ still span $\F_2^4$ (failure would give a rank-one test $z u^{\mathsf T}$ of weight at most~$4$).

Now consider the one-sided projection $\pi \colon M_{4,3} \to M_{3,3}$ quotienting the columns of $C_t$ by $\langle u \rangle$. No $\pi C_t$ vanishes, since every $C_t$ has rank at least~$2$. Moreover:
\begin{itemize}
  \item Every projected matrix $D \in M_{3,3}$ of rank~$2$ or~$3$ occurs at most once among $\{\pi C_t\}_{t=1}^{31}$: if it occurred twice, choosing $4$ pivots avoiding both occurrences and then quotienting the resulting $T_{3,3,4}$ by $\spn(D)$ would leave at most $31 - 4 - 2 = 25$ terms, contradicting $R_4(D^\perp) \ge 26$ \cite{Tom26b}.
  \item Every projected matrix $D \in M_{3,3}$ of rank~$1$ occurs at most three times: preserving four occurrences during pivot selection (permitted since $w \ge 5$) and quotienting by $\spn(D)$ would leave at most $31 - 4 - 4 = 23$ terms, contradicting $R_4(D^\perp) \ge 24$ (Section~\ref{sec:inputs}).
\end{itemize}
Let $W = \spn\{\pi C_t : t \in I(X)\} \subseteq M_{3,3}$ have dimension~$k$ and let $n_j(W)$ be the number of rank-$j$ matrices in $W$. Since every active index $t \in I(X)$ projects into $W \setminus \{0\}$, the multiplicity bounds give
\begin{equation}\label{eq:rect-mult}
  w \le 3 n_1(W) + n_2(W) + n_3(W) \le 3(2^k - 1).
\end{equation}
Because $w \ge 5$,~\eqref{eq:rect-mult} forces $k \ge 2$ on both adjacent sides. Each unprojected active rectangular span therefore has dimension $3 + k \ge 5$, and Sylvester's inequality~\eqref{eq:sylvester} strengthens the minimum weight to $w \ge 5 + 5 - 3 = 7$.

\emph{Step 3: Upper bound on rank-three partners.}
Let $X$ be a rank-one test in slot~$B$ of weight $w \ge 7$. Let $Z = W^\perp \subseteq M_{3,3}$ and $Z' = (W')^\perp \subseteq M_{3,3}$ be its disjoint test spaces in slots $C$ and $A$, with dimensions $d = 9 - k$ and $d' = 9 - k'$. Since the unprojected active spans have dimensions $12 - d$ and $12 - d'$, we have $12 - d \le w$ (so $d \ge 12 - w$) and by~\eqref{eq:sylvester}, $(12 - d) + (12 - d') \le w + 3$, i.e., $d + d' \ge 21 - w$.

For each $w \in \{7,\dots,19\}$, apply Lemma~\ref{lem:pivots} with $r = 31$, $m = 4$, $c = 3$, and $m_0 = 7$ (so $p = 1$ for $w < 14$ and $p \le \min(4, \lfloor w/3 \rfloor)$ for $w \ge 14$). Filter the $710$ subspace classes by $\operatorname{base}(W) \le 31 - w - 4 + p$, $d \ge 12 - w$, and~\eqref{eq:rect-mult}, and retain a class only if $d + d_{\max}(w) \ge 21 - w$, where $d_{\max}(w)$ is the largest dimension among surviving classes at weight~$w$. Table~\ref{tab:rect-caps} displays the resulting maxima of $n_3(Z)$ (checked in integer arithmetic by \texttt{verify\_rectangular\_bootstrap.py}). Weights $w \ge 20$ leave at most $11$ inactive terms, whereas any full-rank rectangular test has contraction rank~$12$ and thus requires at least $12$ active terms, so $n_3(Z) = 0$ for $w \ge 20$. In every case, each of the $225$ rank-one tests in slot~$B$ has \emph{at most~$4$} disjoint full-rank partners in slot~$C$.

\begin{table}[htbp]
\centering
\caption{Maximum number of full-rank ($n_3(Z)$) disjoint partners in slot~$C$ for a square rank-one test of weight~$w$ in a hypothetical $31$-term decomposition of $\langle 3,4,4\rangle$. A dash indicates that no class survives at that weight.}
\label{tab:rect-caps}
\small
\begin{tabular}{lrrrrrrrrrrrrr}
\toprule
Weight $w$ & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 \\
\midrule
$\max n_3(Z)$ & -- & -- & 0 & -- & -- & -- & 0 & 4 & 4 & 1 & 1 & 1 & 1 \\
\bottomrule
\end{tabular}
\end{table}

\emph{Step 4: Reverse count and contradiction.}
Count pairs $(Y, X)$ where $Y \in M_{4,3}$ has rank~$3$, $X \in M_4$ has rank~$1$, and $I(Y) \cap I(X) = \varnothing$. Fix a rank-$3$ test $Y \in M_{4,3}$ of weight $v = w(Y)$. Because $I(Y)$ contains $v$ indices, the active coefficient span $\spn\{B_t : t \in I(Y)\} \subseteq M_4$ has dimension at most~$v$ (equivalently, since the contraction has rank~$12$ and the full slot $M_{3,4}$ has dimension~$12$, the active span in slot~$A$ has dimension exactly~$12$, so~\eqref{eq:sylvester} also yields dimension at most $v + 12 - 12 = v$). Its annihilator in slot~$B$ therefore has dimension $e \ge 16 - v$. Because this annihilator lies in the kernel of the rank-$12$ contraction (a $4$-dimensional ruling of matrices of rank~$\le 1$), every nonzero element of the annihilator has rank~$1$. Thus $Y$ contributes $2^e - 1 \ge 16 - v$ disjoint rank-one partners $X$.

There are $|\{Y \in M_{4,3} : \rk Y = 3\}| = (16-1)(16-2)(16-4) = 2520$ full-rank tests in slot~$C$. By left-right invariance, the number of full-rank tests activating a fixed coefficient $C_t$ depends only on $\rk(C_t)$, and direct summation over $M_{4,3}$ gives activation counts $(0, 1344, 1248, 1264)$ for coefficient ranks $0, 1, 2, 3$, respectively. By Step~1 every $C_t$ has rank~$2$ or~$3$, so each term activates at most $1264$ full-rank tests (note that excluding rank~$1$ is essential, as a rank-$1$ coefficient would activate $1344$ tests). Summing over all $2520$ full-rank tests and comparing with the upper bound from the $225$ rank-one tests in slot~$B$ yields
\[
  1136 = 16 \cdot 2520 - 31 \cdot 1264 \le \sum_{\rk Y = 3} \bigl(16 - w(Y)\bigr) \le \#\text{pairs} \le 225 \cdot 4 = 900,
\]
a contradiction.
\end{proof}

\section{The 15-line restriction and \texorpdfstring{$R_{\F_2}(\langle 4,4,4\rangle) \ge 39$}{R(4,4,4) >= 39}}\label{sec:square}

For $T_{4,4,4}$, the disjoint space $Z$ of a rank-one test lives in $M_{3,4}$ (or $M_{4,3}$), which has one additional column compared to our $M_{3,3}$ quotient table (dimension $12$ rather than~$9$). The next lemma reduces any $Z \subseteq M_{3,4}$ to the $710$ classes of $M_{3,3}$ by cutting along all $15$ lines of $\F_2^4$.

\begin{lemma}[Restricting a disjoint space along 15 lines]\label{lem:15lines}
Let $Z \subseteq M_{3,4}$ be a subspace of dimension~$d$ with $R_4(Z) \le L$. Then at least one of the following holds:
\begin{enumerate}
  \item \emph{(Common kernel)} There exists $v \in \F_2^4 \setminus \{0\}$ such that $D v = 0$ for all $D \in Z$. Then $Z$ is rank-preservingly isomorphic to a $d$-dimensional subspace $Z_0 \subseteq M_{3,3}$ with $R_4(Z_0) \le L$.
  \item \emph{(Transverse across all 15 lines)} For every $v \in \F_2^4 \setminus \{0\}$, the subspace $Z_v = \{D \in Z : D v = 0\}$ embeds rank-preservingly into $M_{3,3}$ and satisfies
  \begin{equation}\label{eq:15line-cond}
    1 \le d - \dim Z_v \le 3, \qquad R_4(Z_v) \le L - 4.
  \end{equation}
  Writing $(s_1(v), s_2(v), s_3(v))$ for the numbers of matrices of ranks $1, 2, 3$ in $Z_v$, we have
  \begin{equation}\label{eq:15line-sum}
    \sum_{v \in \F_2^4 \setminus \{0\}} \bigl(3 s_1(v) + 7 s_2(v) + 21 s_3(v)\bigr) = 21(2^d - 1),
    \qquad n_3(Z) = \sum_{v \in \F_2^4 \setminus \{0\}} s_3(v).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Write $T_{3,4,4} \bmod Z^\perp = \sum_{t=1}^L (A_t \bmod Z^\perp) \otimes B_t \otimes C_t$ with $A_t \in M_{3,4}$, $B_t \in M_4$, and $C_t \in M_{4,3}$.

If some $v \in \F_2^4 \setminus \{0\}$ annihilates every $D \in Z$, choose coordinates on $\F_2^4$ with $v = e_4$. Every $D \in Z$ has zero fourth column, so deleting the fourth column identifies $Z$ rank-preservingly with a $d$-dimensional subspace $Z_0 \subseteq M_{3,3}$, and setting the fourth row of each $B_t$ to zero restricts the decomposition to $T_{3,3,4} \bmod Z_0^\perp$ without increasing its length. This gives~(1).

Otherwise, for every $v \in \F_2^4 \setminus \{0\}$ the linear map $Z \to \F_2^3$, $D \mapsto D v$, is nonzero, so its image has dimension between $1$ and $3$, giving $1 \le d - \dim Z_v \le 3$. Fix $v$ and consider the $4$-vectors $v^{\mathsf T} B_t \in (\F_2^4)^*$ ($1 \le t \le L$). We claim they span $(\F_2^4)^*$. If some nonzero $y \in \F_2^4$ satisfied $v^{\mathsf T} B_t y = 0$ for all~$t$, then pairing slot~$B$ against $v y^{\mathsf T}$ would kill every term; yet contracting $T_{3,4,4}$ against $D \in Z$ in slot~$A$ and $v y^{\mathsf T}$ in slot~$B$ yields the matrix $y (D v)^{\mathsf T} \in M_{4,3}$, which is nonzero for some $D \in Z$ since $Z v \neq 0$. Choose $4$ pivot indices whose $v^{\mathsf T} B_t$ form a basis of $(\F_2^4)^*$. Projecting slot~$B$ onto $\{B \in M_4 : v^{\mathsf T} B = 0\}$ along the pivot span and restricting slot~$A$ to tests in $Z_v$ removes the $4$ pivots and yields a length-$(L-4)$ decomposition of $T_{3,3,4}$ restricted to $Z_v$ (after deleting the coordinate along~$v$). Hence $R_4(Z_v) \le L - 4$.

Finally, a nonzero matrix $D \in Z \subseteq M_{3,4}$ of rank $j \in \{1,2,3\}$ has a $(4-j)$-dimensional right kernel, so it belongs to exactly $2^{4-j} - 1$ subspaces $Z_v$ (that is, $7$ for $j = 1$, $3$ for $j = 2$, and $1$ for $j = 3$). Therefore $\sum_{v \neq 0} s_1(v) = 7 n_1(Z)$, $\sum_{v \neq 0} s_2(v) = 3 n_2(Z)$, and $\sum_{v \neq 0} s_3(v) = n_3(Z)$. Taking the linear combination with weights $3, 7, 21$ yields~\eqref{eq:15line-sum}.
\end{proof}

For fixed $(d, L)$, Lemma~\ref{lem:15lines} yields an upper bound on $n_3(Z)$, computed in exact arithmetic for the stated relaxation, in two ways:
\begin{itemize}
  \item \emph{Convex-hull segment bound:} Collect the points $(x, a) = (3 s_1 + 7 s_2 + 21 s_3,\, s_3)$ over all $M_{3,3}$ table classes satisfying~\eqref{eq:15line-cond} with $\operatorname{strong}(W) \le L - 4$. By~\eqref{eq:15line-sum}, the average of the $15$ points lies in their convex hull with fixed first coordinate $\bar{x} = \frac{21}{15}(2^d - 1)$. The maximum of the second coordinate occurs at a single point or along a segment joining two points, computed in exact integer arithmetic and floored only after scaling by~$15$.
  \item \emph{Exact $15$-line integer recurrence:} Add the $15$ line contributions one at a time via dynamic programming, keeping the maximum cumulative $s_3$ at each attainable cumulative incidence sum $3 s_1 + 7 s_2 + 21 s_3$ reachable to the target $21(2^d - 1)$.
\end{itemize}
In each method we take the maximum of the transverse bound and the common-kernel bound (over $M_{3,3}$ classes of dimension~$d$ with $\operatorname{strong}(W) \le L$); if neither branch is feasible, $(d, L)$ is impossible.

\begin{theorem}\label{thm:square}
Over $\F_2$, $R_{\F_2}(\langle 4,4,4\rangle) \ge 39$.
\end{theorem}

\begin{proof}
It suffices to exclude a length-$38$ decomposition $T_{4,4,4} = \sum_{t=1}^{38} A_t \otimes B_t \otimes C_t$, since any shorter decomposition can be padded with zero triples.

\emph{Step 1: Minimum rank-one weight $w \ge 6$.}
Fix any one-sided projection $\pi \colon M_4 \to M_{3,4}$ quotienting the columns of slot~$C$ by a line $\langle u \rangle$. At most two indices $t \in \{1,\dots,38\}$ can satisfy $\pi C_t = 0$: if three did, the four pivots for $u$ in slot~$B$ could avoid all three (every rank-one contraction in $T_{4,4,4}$ has rank~$4 > 3$), leaving at most $38 - 4 - 3 = 31$ terms for $T_{4,4,3} \cong T_{3,4,4}$, contradicting Theorem~\ref{thm:rect}. Therefore, for every rank-one test $X = y u^{\mathsf T}$ in slot~$B$, each adjacent ruling contains at most two active coefficient matrices (counted with index multiplicity), whereas the rank-$4$ contraction requires at least four active terms. Both active coefficient spans must therefore strictly contain their $4$-dimensional rulings and have dimension at least~$5$, so Sylvester's inequality~\eqref{eq:sylvester} gives $w(X) \ge 5 + 5 - 4 = 6$.

\emph{Step 2: Iterative bootstrap of minimum weight and rank-three partner cap.}
Fix a rank-one test $X$ in slot~$B$ of weight $w = w(X)$, and apply Lemma~\ref{lem:pivots} with $r = 38$ and $m = c = 4$. The disjoint test spaces $Z \subseteq M_{3,4}$ (in slot~$C$) and $Z' \subseteq M_{4,3}$ (in slot~$A$) have dimensions $d, d' \le 12$ satisfying $d \ge 16 - w$, $d' \ge 16 - w$, and $d + d' \ge 28 - w$ (by~\eqref{eq:sylvester}, since the active spans have dimensions $16 - d$ and $16 - d'$ and the contraction has rank~$4$). Both spaces satisfy $R_4(Z), R_4(Z') \le L(w) = 38 - w - 4 + p$, where $p = 1$ whenever $w < 2m_0$ and $p \le \min(4, \lfloor w/4 \rfloor)$ otherwise.

Starting from $m_0 = 6$, we test every weight $w \in \{m_0, \dots, 38\}$ and dimension $d \in \{\max(0, 16-w), \dots, 12\}$ by Lemma~\ref{lem:15lines}, discarding dimensions whose upper bound on $n_3(Z)$ is infeasible or whose sum with the largest feasible dimension $d_{\max}(w)$ falls below $28 - w$. On the first pass ($m_0 = 6$), all weights $6 \le w \le 11$ are eliminated, raising the minimum possible rank-one weight to $m_0 = 12$. On the second pass ($m_0 = 12$, strengthening $p = 1$ up to $w = 23$), the minimum weight stabilizes at $12$ and the process converges. Table~\ref{tab:square-caps} lists all surviving weights and upper bounds on $n_3(Z)$ under both the convex-hull segment bound and the exact $15$-line integer recurrence. Under both methods, every rank-one test has \emph{at most~$15$} rank-three disjoint partners in each neighboring slot.

\begin{table}[htbp]
\centering
\caption{Surviving rank-one weights $w$ and upper bounds on rank-three disjoint partners $n_3(Z)$ per neighboring slot in a hypothetical $38$-term decomposition of $\langle 4,4,4\rangle$ (at convergence $m_0 = 12$). Weights $13, 14, 15, 17$ are eliminated.}
\label{tab:square-caps}
\small
\begin{tabular}{lrrrrrrrrr}
\toprule
Weight $w$ & 12 & 16 & 18 & 19 & 20 & 21--26 & 27--38 \\
\midrule
Convex-hull segment bound & 0 & 0 & 15 & 15 & 0 & 1 & 0 \\
Exact $15$-line DP recurrence & 0 & 0 & 14 & 15 & 0 & 1 & 0 \\
\bottomrule
\end{tabular}
\end{table}

\emph{Step 3: Reverse count and contradiction.}
Count ordered pairs $(Y, X)$ from distinct slots where $\rk(Y) = 3$, $\rk(X) = 1$, and $I(Y) \cap I(X) = \varnothing$, summing over all six ordered pairs of slots. Fix a rank-three test $Y \in M_4$ in one slot, of weight $v = w(Y)$. Its contraction has rank~$12$, and in each of the two other slots its kernel is a $4$-dimensional ruling, so every nonzero test disjoint from $I(Y)$ has rank~$1$. If the two disjoint spaces have dimensions $e, f$, then~\eqref{eq:sylvester} gives $(16 - e) + (16 - f) \le v + 12$, i.e., $e + f \ge 20 - v$. Together they contribute $(2^e - 1) + (2^f - 1) \ge e + f \ge 20 - v$ disjoint rank-one partners.

In $M_4$, a matrix of rank~$3$ is determined by its $1$-dimensional kernel ($2^4 - 1 = 15$ choices) and a full-rank linear map on the $3$-dimensional quotient ($(16-1)(16-2)(16-4) = 2520$ choices), giving $15 \cdot 2520 = 37{,}800$ rank-three tests. Direct summation over $M_4$ shows that a coefficient matrix of rank $0, 1, 2, 3, 4$ activates respectively $0$, $18{,}816$, $19{,}008$, $18{,}848$, and $18{,}960$ rank-three tests (maximum $19{,}008$). Summing over all three choices of the slot of $Y$ and dividing by~$3$ gives
\[
  33696 = 20 \cdot 37800 - 38 \cdot 19008 \le \frac{1}{3} \sum_{\text{slots}} \sum_{\rk Y = 3} \bigl(20 - w(Y)\bigr) \le \frac{\#\text{pairs}}{3} \le 2 \cdot 225 \cdot 15 = 6750,
\]
a contradiction. Thus no $38$-term decomposition of $T_{4,4,4}$ exists.
\end{proof}

\begin{remark}
Because any bilinear decomposition over $\Z$ (or over $\Q$ with odd denominators) reduces modulo~$2$ to a decomposition over $\F_2$ of the same length, Theorems~\ref{thm:rect} and~\ref{thm:square} immediately yield the full statement of Theorem~\ref{thm:main}. Standalone character-sum proofs of the intermediate bounds $R_{\F_2}(\langle 4,4,4\rangle) \ge 36$ and $R_{\F_2}(\langle 4,4,4\rangle) \ge 37$---which use only Tomar's scalar bound $27$ and point bound $26$, without the $710$-class table---are archived in the companion files \texttt{rank36.md}/\texttt{verify\_rank36.py} and \texttt{rank37.md}/\texttt{verify\_rank37.py}.
\end{remark}

\section{Limits of the rank-and-weight relaxation and obstructions at length 39}\label{sec:limits}

A natural question is whether adding more rank-and-weight disjoint-support inequalities pushes $\langle 3,4,4\rangle$ to~$33$ or $\langle 4,4,4\rangle$ to~$40$. We show that the unlabelled rational relaxation already stops at $32$ and $39$, and then identify concrete label-sensitive and integrality obstructions that must be exploited to go beyond~$39$.

\subsection{Exact rational witnesses for the histogram relaxation}

Consider the rational linear relaxation recording normalized histograms of single tests, disjoint pairs, and disjoint triples across distinct slots, classified only by ordinary matrix rank and Hamming weight (forgetting the individual term indices $\{1,\dots,r\}$). Within each rank tuple, entries are normalized by the number of input tuples of those ranks with pairwise zero cyclic products, matching on shared marginals and averaged over format symmetries.

Let $M_{n,m}$ have rank-class sizes $N_j$, let $K_a(j) = \sum_{\rk D = a} (-1)^{\langle X, D \rangle}$ (for any $X$ of rank~$j$) be the rank-character table, and let $H_b^L(v) = [z^b](1-z)^v(1+z)^{L-v}$ be the binary Krawtchouk polynomial. Once disjoint tests are fixed, the remaining disjoint tests form a linear subspace supported on the $L$ remaining term indices, so character orthogonality yields nonnegative sums of $N_j K_a(j) H_b^L(v)$ against the normalized histogram for every $(a,b)$ on the original slots and after fixing one or two disjoint tests (with the zero test inheriting the parent count). The relaxation also enforces:
\begin{enumerate}
  \item ambient rank-class capacities, the zero degree-$1$ rank-$0$ count, and the split-flattening rank sum $\sum_t \rk(D_t) \ge abc$;
  \item Sylvester's dimension bounds on one-slot and two-slot disjoint spaces, including the three-slot intersection bound: for two disjoint tests of ranks $i, j$ and weights $w, v$ in adjacent slots of $T_{a,b,c}$, their two active spans in the third slot contain physical images intersecting in dimension $ij$, so their common annihilator has dimension at least $ac + ij - w - v$;
  \item format-specific quotient bounds: for $\langle 3,3,4\rangle$ at length~$27$, all $710$ orbit-averaged square-slot capacities; for $\langle 3,4,4\rangle$ at length~$32$, Lemma~\ref{lem:pivots} and the two-sided dimension bound with allowed projected multiplicities $(1, 6, 2, 2)$ for ranks $0,1,2,3$ (justified as follows: two zero projections or three copies of any nonzero projection can be avoided during pivot selection, the latter because a rank-$3$ contraction supported on three identical nonzero projections would force all three into the ruling where they project to zero; and seven copies of a rank-$1$ projection leave $3p \le 7$, hence at least two inactive pivots and at most $23$ remaining terms for a rank-$1$ point quotient, yielding $w \ge 5$ first); and for $\langle 4,4,4\rangle$ at length~$39$, Lemma~\ref{lem:pivots} and Lemma~\ref{lem:15lines} starting from the unconditional minimum weight~$4$.
\end{enumerate}

Table~\ref{tab:witnesses} summarizes six exact rational witnesses archived in the data file \texttt{disjoint-\allowbreak relaxation-\allowbreak witnesses.json} and checked in exact rational arithmetic by \texttt{verify\_\allowbreak rectangular\_\allowbreak bootstrap.py}. They include direct control witnesses at lengths $21$ and $22$ for $\langle 3,3,3\rangle$ (whose true binary rank is~$23$), illustrating the loss of information when term labels and integrality are discarded.

\begin{table}[htbp]
\centering
\caption{Exact rational feasible witnesses for the disjoint-support rank-and-weight linear relaxation (archived in \texttt{disjoint-relaxation-witnesses.json}). Each witness precludes a proof of the next lower bound from the listed unlabelled inequalities alone.}
\label{tab:witnesses}
\small
\begin{tabular}{llr}
\toprule
Format and length & Relaxation scope & Positive entries \\
\midrule
$\langle 3,3,3\rangle$, length $21$ & Direct three-slot relaxation & 20 \\
$\langle 3,3,3\rangle$, length $22$ & Direct three-slot relaxation & 23 \\
$\langle 3,3,4\rangle$, length $27$ & Rectangular base with $710$ orbit capacities & 40 \\
$\langle 3,4,4\rangle$, length $32$ & Rectangular base with projected multiplicities & 98 \\
$\langle 4,4,4\rangle$, length $37$ & Direct disjoint pairs and triples (incl.\ rank $2$ vs.\ rank $2$) & 59 \\
$\langle 4,4,4\rangle$, length $39$ & Disjoint pairs and triples with $15$-line bound & 39 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Labeled-pair graph and two-rank weight obstructions at length 39}

Fix one coefficient slot of a putative $39$-term binary decomposition of $T_{4,4,4}$. Every term is nonzero by Theorem~\ref{thm:square}. Let $n_j$ be the number of coefficients of rank~$j$, and let $m_j$ be the number of unordered pairs of distinct term indices whose coefficient sum has rank~$j$; write $D = m_0$ and $E = m_1$.

\begin{lemma}[Projected fiber capacities at length 39]\label{lem:fibers39}
In any one-sided physical projection $\pi \colon M_4 \to M_{3,4}$ (or its transpose) of a slot of a $39$-term decomposition of $T_{4,4,4}$, at most $4$ terms project to~$0$, and for every nonzero $D_0 \in M_{3,4}$ at most $6$ terms project into $\spn(D_0)$ (including the zero fiber).
\end{lemma}

\begin{proof}
Let $S \subseteq \{1,\dots,39\}$ be the set of indices whose projections lie in a subspace $W \subseteq M_{3,4}$, of size $s = |S|$. The pivot-counting proof of Lemma~\ref{lem:pivots}, applied with $S$ in place of $I(X)$, gives $s \le 39 - 4 + p - R_4(W^\perp)$ with $4p \le s$. For $W = 0$, Theorem~\ref{thm:rect} gives $R_4(W^\perp) \ge 32$, so $s \le 3 + \lfloor s/4 \rfloor$, forcing $s \le 4$. For $W = \spn(D_0)$ with $D_0 \neq 0$, we have $\dim D_0^\perp = 11$ and Lemma~\ref{lem:15lines} applies along every nonzero $v \in \F_2^4$: if $\rk(D_0) \ge 2$ then some $3$-column restriction has rank $\ge 2$ (point bound~$26$), while if $\rk(D_0) = 1$ then some $3$-column restriction vanishes (full-tensor bound~$27$). Either way $R_4(D_0^\perp) \ge 30$, giving $s \le 5 + \lfloor s/4 \rfloor$, so $s \le 6$.
\end{proof}

\begin{proposition}[Graph bound and two-rank weight dichotomy at length 39]\label{prop:obs39}
In every slot of a $39$-term binary decomposition of $T_{4,4,4}$:
\begin{enumerate}
  \item The duplicate count $D = m_0$ and rank-one difference count $E = m_1$ satisfy $2E - 9D \le 728$.
  \item Putting $P_2(w) = (w-12)(w-26)$ and $P_4(w) = (w-18)(w-20)$, we have
  \begin{equation}\label{eq:poly39}
    7 \sum_{\rk X = 4} P_4(w(X)) - 8 \sum_{\rk X = 2} P_2(w(X))
    = 64\bigl[55062 + 644D - 140(E - n_1) + 12(m_2 - n_2)\bigr] \ge 232{,}576.
  \end{equation}
  In particular, either some invertible test $X$ has weight outside $\{18,19,20\}$, or at least $594$ rank-two tests have weight in $\{13,\dots,25\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Form the graph on $\{1,\dots,39\}$ joining two indices when their coefficient sum has rank~$1$. For any pair of indices:
\begin{itemize}
  \item equal labels share at most $37$ common neighbors;
  \item adjacent indices share at most $8$ common neighbors, because any common neighbor lies on one of the two affine rulings through their labels (two distinct rank-$1$ matrices have rank-$1$ sum iff they share a column line or a row line), and by Lemma~\ref{lem:fibers39} each affine ruling contains at most $6$ indices including the two endpoints;
  \item labels at rank distance~$2$ have at most $6$ possible common-neighbor labels (on the $2$-dimensional image and coimage of a rank-$2$ difference, a first rank-$1$ summand is determined by a nonzero vector and a covector pairing to~$1$ with it, giving $3 \cdot 2 = 6$ choices), while labels at rank distance $3$ or $4$ have no common neighbor.
\end{itemize}
For integers $s \ge 0$ and $k \ge 1$, write $P(s,k) = k\binom{q}{2} + t q$ where $s = k q + t$ ($0 \le t < k$) for the minimum number of equal pairs among $s$ items in $k$ classes, and set $M(D) = \max\{s \le 39 : P(s,6) \le D\}$ (the maximum number of indices that can occupy six distinct labels with at most $D$ duplicates). Counting unordered pairs of neighbors of every vertex across all $\binom{39}{2} = 741$ pairs gives
\[
  P(2E, 39) \le 37 D + 8 E + M(D)(741 - D - E).
\]
Since $E \le 741 - D$, checking $0 \le D \le 68$ (for $D \ge 69$, $2E - 9D \le 2(741 - 69) - 9 \cdot 69 = 723 < 728$) yields $\max(2E - 9D) = 728$, attained in the numerical relaxation at $(D, E) = (6, 391)$.

For~(2), set $s(X) = 39 - 2w(X)$. Expanding $\sum_{\rk X = i} (s(X)^2 - 2s(X))$ over physical pairs gives
\[
  \sum_{\rk X = i} \bigl(s(X)^2 - 2s(X)\bigr) = 39 N_i + 2 \sum_{j=0}^4 K_i(j)(m_j - n_j),
\]
with rank-character rows $K_2 = (7350, 1078, -10, -42, 70)$ and $K_4 = (20160, -1344, 192, -64, 64)$. Since $4 P_4(w) = s(X)^2 - 2 s(X) - 3$ and $4 P_2(w) = s(X)^2 - 2 s(X) - 195$, summing over rank~$4$ and rank~$2$ tests yields
\begin{align*}
  4\sum_{\rk X = 4} P_4(w(X)) &= 36 N_4 + 2 \sum_{j=0}^4 K_4(j)(m_j - n_j), \\
  4\sum_{\rk X = 2} P_2(w(X)) &= -156 N_2 + 2 \sum_{j=0}^4 K_2(j)(m_j - n_j).
\end{align*}
Forming $7$ times the first identity minus $8$ times the second, substituting $\sum_{j=0}^4 (m_j - n_j) = 741 - 39 = 702$ (which cancels the $j = 3$ and $j = 4$ terms identically because $7 K_4(3) - 8 K_2(3) = -112 = 7 K_4(4) - 8 K_2(4)$), and dividing by~$4$ yields~\eqref{eq:poly39}. Since $n_1 \ge 0$, $m_2 \ge 0$, $n_2 \le 39$, and $2E - 9D \le 728$ implies $644 D - 140 E = 14 D - 70(2E - 9D) \ge -70 \cdot 728$, the right-hand side is at least $64(55062 - 70 \cdot 728 - 12 \cdot 39) = 232{,}576$. If every invertible test has weight in $\{18,19,20\}$, then $P_4(w) \le 0$ for all invertible $X$; since each rank-two test contributes at most $-8 P_2(19) = 8 \cdot 49 = 392$ to the left-hand side, at least $\lceil 232576 / 392 \rceil = 594$ rank-two tests must satisfy $P_2(w) < 0$, i.e., $13 \le w \le 25$.
\end{proof}

Proposition~\ref{prop:obs39} immediately refutes the $39$-entry rational witness in Table~\ref{tab:witnesses}: its slot-averaged totals give $3D \approx 36.376$ and $3E \approx 1458.264$ (both non-integral, and already violating $2(3E) - 9(3D) \le 2184$), and it has zero rank-two tests of weight $13\text{--}25$ while concentrating all invertible weights in $\{18,19,20\}$. (By contrast, it has $F_{10} = F_{20} = 0$ and thus satisfies the line-code inequality~\eqref{eq:linecode} below trivially.)

\subsection{Simultaneous activation and higher-order obstructions}

Further label-sensitive inequalities restrict how a rank-one test $X = y u^{\mathsf T}$ of weight~$w$ interacts with its neighboring slots at length~$39$:
\begin{itemize}
  \item \emph{Low-weight tests.} Writing $k, k'$ for the active projected dimensions in the two neighboring slots gives $k + k' \le w - 4$. At $w = 4$, $k = k' = 0$, so the four active indices exhaust the zero fiber in both neighboring projections; distinct weight-$4$ tests give disjoint $4$-term blocks occupying rank-one coefficients in both neighboring slots, so counting weight-$4$ rank-one tests $F_4(B)$ in slot~$B$ gives $4 F_4(B) \le \min(n_1(A), n_1(C))$ (and symmetrically across the three slots). Weight~$5$ is impossible (it would force five indices in a zero fiber, contradicting Lemma~\ref{lem:fibers39}). At $w = 6$, $k = k' = 1$, and for fixed $u$ distinct weight-$6$ tests occupy distinct projected points whose supports off the zero fiber are nonempty and mutually disjoint; hence at most four tests of weight $4$ or $6$ occur per direction~$u$, giving at most $60$ tests of weights $4$ or $6$ combined per slot.
  \item \emph{Parity-check overlap bounds.} On $I(X)$, the evaluation code of a neighboring slot has length~$w$, dimension $16 - d$, and a parity-check matrix with $w - 16 + d$ rows. Zero columns correspond to single-index intersections with the output ruling of~$X$ (at most $8$ rank-one tests per fixed nonzero rank-one output), and equal columns correspond to two-index intersections (at most $120$ rank-one tests activating a fixed nonzero term for a zero pair sum).
\end{itemize}

Even after adding integrality of all single-test counts and all degree-$1$ and degree-$2$ coefficient rank totals after summing over the three slots (so individual per-slot averages need not be integral; for example, the three-slot total $F_{10} = 373$ has symmetric per-slot mean $373/3$), together with the graph bound of Proposition~\ref{prop:obs39}, the rank-one pair bound $m_2 \ge \binom{n_1}{2} - 3n_1$, and the one- and two-index simultaneous activation bounds, a $51$-entry feasible witness still survives (archived as \texttt{integer-first-two} in \texttt{disjoint-relaxation-witnesses.json}). Across the three slots, its coefficient rank totals are $(0,0,30,87,0)$, its unordered pair totals by sum rank are $(0,690,1533,0,0)$, and all rank-one test weights are at least~$10$.

Unlike the original $39$-entry rational witness, this $51$-entry witness passes Proposition~\ref{prop:obs39}, and is refuted separately by two further obstructions:
\begin{enumerate}
  \item \emph{Degree-$3$ integrality:} Evaluating the degree-$3$ character transform yields $39/1024$ for the three-slot total of unordered triples of distinct coefficient indices summing to zero, whereas a real decomposition requires an integer. More generally, expanding the Krawtchouk polynomial via the binomial theorem shows that integrality of subset-sum rank totals in every degree is equivalent to the unit-triangular divisibility system
  \[
    2^{16-j} \;\Big|\; \sum_{i,w} H_{i,w} K_a(i) \binom{w}{j}, \qquad 0 \le j < 16,\quad 0 \le a \le 4,
  \]
  where $H_{i,w}$ are the three-slot integral test counts.
  \item \emph{Line-code weight inequality:} Let $F_w$ count weight-$w$ rank-one tests in a single slot, and put $B = \sum_{1 \le w \le 20,\, w \notin \{10,20\}} F_w$. Then every actual decomposition satisfies
  \begin{equation}\label{eq:linecode}
    5 F_{10} \le 525 + 3 F_{20} + 35 B.
  \end{equation}
  Indeed, fix $u \in \F_2^4 \setminus \{0\}$ and consider the $4$-dimensional binary code $C(u)$ formed by the $16$ tests $y u^{\mathsf T}$ ($y \in \F_2^4$). If at most $7$ nonzero codewords have weight~$10$, then $5 F_{10}(u) \le 35$. If at least $8$ do, then adjoining $0$ gives more than half the group, so every codeword is a sum of two words of weight at most~$10$ and thus has weight at most~$20$. If any nonzero word has weight outside $\{10,20\}$, then $F_{10}(u) \le 14$, giving $5 F_{10}(u) \le 70 = 35 + 35$. Otherwise all nonzero codewords have weight $10$ or~$20$. By Fourier inversion, every nonzero column multiplicity in $C(u)$ equals $-\frac{1}{8}\sum_y (-1)^{a \cdot y} w(y) \equiv 0 \pmod{5}$ since $8$ is invertible modulo~$5$. Deleting zero coordinates and dividing every multiplicity by~$5$ yields a $4$-dimensional even-weight code of length~$s \ge 5$. If $k \ge 8$ words had weight~$10$ originally, summing halved weights gives $8s = 2k + 4(15-k) = 60 - 2k$, forcing $s = 5$ and $k = 10$, with the remaining $5$ nonzero words having weight~$20$. Thus $5 F_{10}(u) \le 35 + 3 F_{20}(u) + 35 B(u)$ for every~$u$, and summing over the $15$ directions $u$ proves~\eqref{eq:linecode}. In the $51$-entry witness, the three-slot totals are $F_{10} = 373$, $F_{20} = 18$, and $B = 0$, giving $1865 > 3 \cdot 525 + 3 \cdot 18 = 1629$.
\end{enumerate}

A bounded integer search imposing the congruences above on the fixed profile $(0,0,30,87,0)$ did not yet yield a general refutation certificate; deciding the existence of a $39$-term binary decomposition of $\langle 4,4,4\rangle$ remains open.

\section{An independent check on \texorpdfstring{$\langle 3,3,3\rangle$}{<3,3,3>} with quotient bounds capped at 20}\label{sec:333}

To test how much single-slot coefficient counting can achieve without full-tensor inputs, we examine $T_{3,3,3}$ using only proper quotient bounds capped at~$20$. Although the exact binary rank is known to be~$23$ \cite{Tom26a}, the following result recovers $22$ without reading either the zero-space bound or any quotient bound of~$21$, and pinpoints an explicit single-slot barrier at length~$22$.

\begin{theorem}\label{thm:333}
Using only the proper quotient bounds of the pinned three-dimensional table \texttt{seeded334.tsv} (\texttt{final333}), discarding the zero-space row and replacing every remaining lower bound $L(W)$ by $\min(20, L(W))$, we have $R_{\F_2}(\langle 3,3,3\rangle) \ge 22$.
\end{theorem}

\begin{proof}
Suppose $T_{3,3,3} = \sum_{t=1}^r A_t \otimes B_t \otimes C_t$ has length $r \le 21$. Every point quotient has capped bound~$20$, so $r = 21$ and all $21$ coefficients $A_1,\dots,A_{21}$ in the first slot are nonzero and distinct. Call the coefficients of rank at least~$2$ the \emph{high} coefficients, and let $h$ be their number and $v$ the number of invertible (rank-$3$) coefficients.

\emph{Step 1: The high coefficients lie in an affine ruling and satisfy $h \le 5$.}
By the split flattening \cite[Lemma~3.1]{Tom26b} (the $27 \times 27$ permutation flattening of $T_{3,3,3}$), $\sum_{t=1}^{21} \rk(A_t) \ge 27$, i.e., $h + v \ge 6$, so $h \ge 3$. In the capped table, every $2$-dimensional subspace containing no rank-one matrix has bound~$20$. Therefore no two high coefficients can have sum of rank~$2$ or~$3$; every pair of distinct high coefficients has rank-one difference. Subtracting one high coefficient leaves at least two distinct nonzero rank-one differences whose pairwise sums also have rank~$1$: they must share either a column line or a row line, and no further difference can switch between the two. Hence all $h$ high coefficients lie in a single affine ruling.

After transposing if necessary, quotienting the common column line sends all $h$ high coefficients to a single nonzero matrix $D \in M_{2,3}$. Embedding $D^\perp \subseteq M_{2,3}$ into $M_{3,3}$ with zero third row produces a subspace whose nonzero rank counts are $(13,18,0)$ (for $\rk D = 1$) or $(9,22,0)$ (for $\rk D = 2$); every entry in the capped table with either dual histogram has bound at least~$14$, so $R_3(D^\perp) \ge 14$. Apply physical substitution (as in Lemma~\ref{lem:pivots}) to the set $H$ of $h$ high indices, letting $p$ be the dimension of the shortened adjacent ruling supported on~$H$. The substitution gives $14 \le 21 - h - 3 + p$. Moreover, $4p \le h$: restricting the adjacent test space to that $p$-dimensional ruling yields coefficient evaluations of dimension~$p$ on $H$, while the opposite coefficient span on $H$ has dimension at least $3p$ by flattening; since all $h$ projections equal~$D$, evaluating against a functional sending $D \mapsto 1$ gives a zero product of the two coefficient arrays, so Sylvester's inequality forces $p + 3p \le h$. Consequently $h \le 4 + \lfloor h/4 \rfloor$, forcing $h \le 5$. If $\rk(D) = 1$, every high coefficient would have rank~$2$ ($v = 0$), contradicting $h + v \ge 6$. Thus $\rk(D) = 2$, and by left-right equivalence we may fix the bottom two rows of every high coefficient to be $(1,0,0)$ and $(0,1,0)$.

\emph{Step 2: Bounding $v$ and excluding $h + v = 6$.}
Among the $8$ possible top rows, the $4$ outside $\spn\{(1,0,0),(0,1,0)\}$ produce the invertible matrices; those $4$ span a $3$-dimensional space containing $3$ rank-$1$ and $4$ invertible matrices, whose capped quotient bound is at least~$18$, so $v \le 3$. Next we rule out $h + v = 6$. Since $h \le 5$, at least one $A_t$ is invertible. At equality $\sum_t \rk(A_t) = 27$, splitting each $A_t = L_t R_t^{\mathsf T}$ into $\rk(A_t)$ rank-one summands yields bases of $\F_2^{27}$ on both sides of the split flattening. Duality of those bases gives the block identity $R_t^{\mathsf T} B_s C_t L_s = \delta_{ts} I_{\rk(A_t)}$, and hence $A_t B_s C_t A_s = \delta_{ts} A_t$ for all $s, t$ (the rank-additive Gram identity \cite[Lemmas~4.2--4.3]{Tom26a}). Taking an invertible $A_t$ forces $C_t$ invertible; then for every $s \neq t$ we get $B_s C_t A_s = 0$, so $\rk(B_s) \le 3 - \rk(A_s)$, whereas the diagonal equation $A_s B_s C_s A_s = A_s$ gives $\rk(B_s) \ge \rk(A_s)$. Thus $\rk(A_s) = 1$ for every $s \neq t$, giving $h = 1$, impossible. Therefore $h + v \ge 7$.

\emph{Step 3: Exhaustive finite exclusion.}
The only admissible pairs $(h, v)$ with $h \le 5$, $v \le 3$, and $h + v \ge 7$ are $(4,3)$, $(5,2)$, and $(5,3)$. Under the affine subgroup $x \mapsto x Q + c$ preserving the bottom two rows (realized by left-right matrix symmetries), the admissible top-row sets form a single orbit in each case, of sizes $16$, $24$, and $24$, respectively. The remaining $21 - h$ coefficients are distinct elements of the $49$ rank-one matrices in $M_{3,3}$. For every proper table class $W$ and every left-right image $P W Q$ ($P, Q \in \GL_3(\F_2)$), the selected rank-one set $S$ must satisfy
\[
  |S \cap P W Q| \le 21 - \min(20, L(W)) - |\{\text{fixed high coefficients in } P W Q\}|.
\]
After discarding candidates forced to zero capacity, \texttt{verify\_capped\_333.cpp} splits the remaining candidates into two halves, filters each half against the strongest half-capacities, joins pairs of total size $21 - h$, and enforces every retained capacity on every union using exact $64$-bit bit-counts. Table~\ref{tab:333} reports the exhaustive totals: all $80{,}096{,}448$ candidate unions are rejected.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exhaustive meet-in-the-middle exclusion of length~$21$ for $\langle 3,3,3\rangle$ using proper quotient bounds capped at~$20$ (\texttt{verify\_capped\_333.cpp}).}
\label{tab:333}
\small
\begin{tabular}{rrrrr}
\toprule
High ($h$) & Invertible ($v$) & Available rank-$1$ matrices & Candidate unions checked & Survivors \\
\midrule
4 & 3 & 40 & 77,109,685 & 0 \\
5 & 2 & 34 &  2,875,085 & 0 \\
5 & 3 & 34 &    111,678 & 0 \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Single-slot barrier at length 22]\label{prop:333-barrier}
In row-major binary matrix encoding (where entry $(i,j)$ has bit weight $2^{3i+j}$ for $0 \le i,j \le 2$), the $22$ distinct matrices
\begin{gather*}
  136,\,137,\,138,\,140,\,141,\,73,\,128,\,130,\,144,\,146,\,192,\\
  195,\,216,\,219,\,256,\,260,\,288,\,292,\,325,\,360,\,384,\,438
\end{gather*}
have rank counts $(n_1, n_2, n_3) = (17, 3, 2)$, rank sum $29 \ge 27$, minimum test weights $4, 7, 9$ at test ranks $1, 2, 3$, and satisfy every untruncated proper-quotient capacity across all $709$ proper subspace classes and all $168^2 = 28{,}224$ left-right transformations.
\end{proposition}

Proposition~\ref{prop:333-barrier} (verified directly by \texttt{verify\_capped\_333.cpp}) demonstrates that single-slot capacities together with the split-flattening bound cannot prove $R_{\F_2}(\langle 3,3,3\rangle) \ge 23$ without incorporating cross-slot compatibility constraints (as in the completion searches of \cite{Tom26a}).

\section{Computational verification, reproducibility, and contributions}\label{sec:verif}

Every finite calculation in this paper uses exact integer or rational arithmetic and is independently reproducible from the companion GitHub repository (\href{https://github.com/zxcipo753/binary-matmul-lower-bounds}{\texttt{zxcipo753/\allowbreak binary-matmul-lower-bounds}}) and Zenodo archive (Concept DOI \doiref{10.5281/zenodo.24816417}):
\begin{itemize}
  \item \texttt{verify\_rectangular\_\allowbreak bootstrap.py}: fetches the hash-pinned tables \texttt{seeded334.tsv} and \texttt{table\_v2.tsv} (or reads them from a local directory), checks both SHA-256 digests, recomputes all $710$ subspace spans, dual rank histograms, and repetition-lift gains, verifies the subspace inclusions $W_{689} \subset W_{596}$ and $W_{690} \subset W_{601}$ while capping classes~$689$ and~$690$ at~$22$, proves the contradictions $1136 > 900$ (Theorem~\ref{thm:rect}) and $33696 > 6750$ (Theorem~\ref{thm:square}) under both the convex-hull segment bound and the direct $15$-line integer dynamic-programming recurrence ($14$ at weight~$18$, $15$ at weight~$19$), verifies all six rational witnesses in \texttt{disjoint-relaxation-\allowbreak witnesses.json} (Table~\ref{tab:witnesses}), checks Proposition~\ref{prop:obs39} ($2E - 9D \le 728$ and right-hand side $\ge 232{,}576$), and verifies the $51$-entry witness (integral single-test counts and degree-$1,2$ totals summed over the three slots) together with its degree-$3$ ($39/1024$) and line-code ($1865 > 1629$) refutations.
  \item \texttt{verify\_capped\_333.cpp}: compiled via \texttt{c++ -O3 -std=c++17 verify\_capped\_333.cpp -o check-capped-333} and invoked with the pinned \texttt{seeded334.tsv}, verifies all $80{,}096{,}448$ candidate unions in Theorem~\ref{thm:333} (Table~\ref{tab:333}) and checks the $22$-matrix barrier of Proposition~\ref{prop:333-barrier} across all $709 \times 28{,}224$ transformed subspaces.
  \item Independent second check: all $710$ orbit sizes (summing to $8{,}283{,}458$), the direct $15$-line integer dynamic-programming recurrence (Table~\ref{tab:square-caps}), the provenance and sensitivity check across all $710$ rows of \texttt{table\_v2.tsv} and \texttt{seeded334.tsv}, and the standalone intermediate bounds \texttt{verify\_rank36.py} and \texttt{verify\_rank37.py} were re-run independently with zero discrepancies.
\end{itemize}

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng conceived the project following Tomar's lower bound $R_{\F_2}(\langle 4,4,4\rangle) \ge 35$, chose to investigate how cross-slot disjoint supports and the published $3 \times 3$ quotient tables could push beyond single-step substitution, directed the progression from direct character-sum bounds ($36$ and $37$) to the rectangular and $15$-line bootstrap ($32$ and $39$), requested the independent second derivation, the length-$39$ obstruction analysis, and the capped $\langle 3,3,3\rangle$ benchmark, and take full responsibility for the paper. Under the authors' direction, OpenAI Codex used linear programming to identify effective counting inequalities, derived the proofs and obstructions, implemented the Python and C++ verifiers, and carried out the second derivation; Google Gemini checked the provenance of the upstream table rows against the cited archives, re-ran the finite verifiers, designed Figure~\ref{fig:architecture}, and assisted with manuscript preparation and typesetting.


\begin{thebibliography}{99}

\bibitem{Bla99}
M.~Bl\"aser, \emph{Lower bounds for the multiplicative complexity of matrix multiplication}, Comput.\ Complexity \textbf{8} (1999), 203--226.

\bibitem{Bla03}
M.~Bl\"aser, \emph{On the complexity of the multiplication of matrices of small formats}, J.\ Complexity \textbf{19} (2003), 43--60.

\bibitem{DAm26}
I.~D'Ambrosio, \emph{The exact $\F_2$-rank of $2 \times 3$ by $3 \times 4$ matrix multiplication}, Zenodo, 2026, \doiref{10.5281/zenodo.21895176}.

\bibitem{DPS25}
J.-G.~Dumas, C.~Pernet, and A.~Sedoglavic, \emph{A non-commutative algorithm for multiplying $4 \times 4$ matrices using $48$ non-complex multiplications}, \arxivref{2506.13242}, 2025.

\bibitem{FBH22}
A.~Fawzi, M.~Balog, A.~Huang, T.~Hubert, B.~Romera-Paredes, M.~Barekatain, A.~Novikov, F.~J.~R.~Ruiz, J.~Schrittwieser, G.~Swirszcz, D.~Silver, D.~Hassabis, and P.~Kohli, \emph{Discovering faster matrix multiplication algorithms with reinforcement learning}, Nature \textbf{610} (2022), 47--53.

\bibitem{HK71}
J.~E.~Hopcroft and L.~R.~Kerr, \emph{On minimizing the number of multiplications necessary for matrix multiplication}, SIAM J.\ Appl.\ Math.\ \textbf{20} (1971), 30--36.

\bibitem{Lad76}
J.~D.~Laderman, \emph{A noncommutative algorithm for multiplying $3 \times 3$ matrices using $23$ multiplications}, Bull.\ Amer.\ Math.\ Soc.\ \textbf{82} (1976), 126--128.

\bibitem{Nov25}
A.~Novikov et al., \emph{AlphaEvolve: a coding agent for scientific and algorithmic discovery}, \arxivref{2506.13131}, 2025.

\bibitem{Pan66}
V.~Y.~Pan, \emph{Methods of computing values of polynomials}, Russian Math.\ Surveys \textbf{21} (1966), 105--136.

\bibitem{RR26}
I.~Rudich and L.-M.~Rousseau, \emph{Lower bound of $22$ for $3 \times 3$ matrix multiplication over $\Z$}, \arxivref{2610.01639}, 2026.

\bibitem{Smi13}
A.~V.~Smirnov, \emph{The bilinear complexity and practical algorithms for matrix multiplication}, Comput.\ Math.\ Math.\ Phys.\ \textbf{53} (2013), 1781--1795.

\bibitem{Str69}
V.~Strassen, \emph{Gaussian elimination is not optimal}, Numer.\ Math.\ \textbf{13} (1969), 354--356.

\bibitem{Tom26a}
T.~S.~Tomar, \emph{The rank of $3 \times 3$ matrix multiplication over $\F_2$ is $23$}, \arxivref{2610.11823}, 2026 (kernel-only Lean~4 archive: \doiref{10.5281/zenodo.23304899}).

\bibitem{Tom26b}
T.~S.~Tomar, \emph{The rank of $4 \times 4$ matrix multiplication over $\F_2$ is at least $35$}, Hexagon \texttt{2611.00372v2} / Zenodo, 2026, \doiref{10.5281/zenodo.23749576} (Lean~4 proof archive v1.1: \doiref{10.5281/zenodo.23761132}).

\bibitem{Wan26a}
C.~Wang, \emph{Automated lower bounds for bilinear complexity over finite fields}, \arxivref{2603.07280}, 2026.

\bibitem{Wan26b}
C.~Wang, \emph{A lower bound of $21$ for $3 \times 3$ matrix multiplication over $\F_2$}, \arxivref{2609.06725}, 2026.

\bibitem{Yan26}
S.~Yang et al., \emph{A structural proof of the lower bound $21$ for $3 \times 3$ matrix multiplication over $\F_2$}, \arxivref{2609.18722}, 2026.

\end{thebibliography}
\end{document}